\documentclass[11pt,a4paper]{article}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage[left=1in,right=1in,top=0.88in,bottom=0.88in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\PAF}{PAF}
\DeclareMathOperator{\CCF}{CCF}
\DeclareMathOperator{\PSD}{PSD}
\DeclareMathOperator{\alt}{alt}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Orb}{Orb}
\DeclareMathOperator{\AGL}{AGL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\ImPart}{Im}

\title{Zero-Drift GPU Subspace Closures for Quaternary Legendre Pairs\\
and Lean~4--Verified Inequivalent Quinary Witnesses of Length~29}

\author{Jiachen Li\thanks{ORCID: \href{https://orcid.org/0009-0001-1908-5900}{0009-0001-1908-5900}. Email: \href{mailto:j44879652@gmail.com}{\texttt{j44879652@gmail.com}}.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We establish algebraic, computational, and formal-verification results for
quaternary ($k=4$) and quinary ($k=5$) Legendre pairs.
For $k=4$, we prove an exact $m=8$ mod-$4$ spectral obstruction at $\ell=88$
that rules out $\mathtt{P0+P1}$ completely and prunes the midpoint tuples of
$\mathtt{P0+P0}$ and $\mathtt{P0+S1}$.
We introduce a zero-drift three-stage GPU cascade engine (\texttt{v6\_fp64})
using immutable FP64 recursion frames, $12$ exact \texttt{atomicAdd} audit
counters, and lossless $\mathtt{P0}$-only shift-by-$m_2$ deduplication.
With \texttt{v6\_fp64}, we obtain unrestricted exhaustive subspace closures
($0$ solutions, all $12$ counters zero) at $\ell=76$ ($\mathtt{P0+S1}$, $12/12$
chunks), $\ell=88$ ($\mathtt{P0+P0}$, $140/140$ chunks, certified by exact
$S_3$ permutation invariance down to the single hit), and $\ell=92$
($\mathtt{P0+P0}$, $2{,}162/2{,}162$ chunks, matching an independent
zero-shared-code FP64 GPU census at $m_1 = 4{,}872{,}120$).
At $\ell=70$, we close $\mathtt{P0+S1}$ and FP64-recertified $\mathtt{P0+BIN}$,
completing all four $2\ell$-bit linear real-PAF families alongside Lebedev's
$\mathtt{P0+P0}$ closure, and we exhaust all $31$ linear ($t=0$) untwisted
cyclic multiplier subgroups ($K \le 24$ orbits) across
$\ell \in \{70,76,88,92,94,100\}$.
For $k=5$, relative to Blackthorn's prior Lean~4--verified witness
\texttt{digits29} ($|\Aut_{\mathrm{aff}}| = 2$) at $\ell=29$, we construct two
new palindromic classes (twisted $H_4 = \langle 12 \rangle$ with
$|\Aut_{\mathrm{aff}}| = 4$, and non-$H_4$ with $|\Aut_{\mathrm{aff}}| = 2$)
and verify in the standalone Lean~4.37.1 kernel (core \texttt{Init} only, zero
Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}) their combinatorial
difference-frequency specification and pairwise complete affine inequivalence
over all $16{,}240$ transforms plus swap.
We also provide an independent pure-integer GPU cross-verification of
Blackthorn's $\ell=19$ exclusion ($61.11\mathrm{B}$ sequences), prove an
inert-prime $p=7$ obstruction at $\ell=34$, and close reflection-symmetry
subspaces at $\ell \in \{29,34,39\}$.
No general unrestricted nonexistence is claimed for any open length.

\end{abstract}

\section{Introduction and Summary of Results}
\label{sec:intro}

Let $k \ge 2$, $\ell \ge 1$, and $\zeta_k = e^{2\pi i/k}$.
A \emph{$k$-ary Legendre pair} of length $\ell$ consists of two sequences
$A, B \in \{1,\zeta_k,\dots,\zeta_k^{k-1}\}^\ell$ whose periodic
autocorrelation functions
$\PAF_X(s) := \sum_{j=0}^{\ell-1} X_j \overline{X_{(j+s)\bmod \ell}}$
satisfy
\begin{equation}
\label{eq:lp-def}
\PAF_A(s) + \PAF_B(s) = -2 \qquad (1 \le s \le \ell - 1).
\end{equation}
In terms of the discrete Fourier transform
$\widehat{X}(r) := \sum_{j=0}^{\ell-1} X_j \omega_\ell^{rj}$
($\omega_\ell = e^{2\pi i/\ell}$) and power spectral density
$\PSD_X(r) := |\widehat{X}(r)|^2$, condition~\eqref{eq:lp-def} is equivalent to
\begin{equation}
\label{eq:psd-def}
\PSD_A(r) + \PSD_B(r) = 2\ell + 2 \qquad (1 \le r \le \ell - 1),
\end{equation}
and summing~\eqref{eq:lp-def} over $0 \le s \le \ell - 1$ gives
$|S_A|^2 + |S_B|^2 = 2$, where $S_X := \widehat{X}(0) = \sum_{j=0}^{\ell-1} X_j$.

\paragraph{Exact integer characterizations ($k=4$ and $k=5$).}
For $k=4$ (even $\ell$), the Gray map
\begin{equation}
\label{eq:gray-map}
A_j = \frac{1+i}{2}(a_j - i b_j), \qquad B_j = \frac{1+i}{2}(c_j - i d_j),
\qquad a,b,c,d \in \{\pm 1\}^\ell,
\end{equation}
yields $2A_j\overline{A_{j+s}} = (a_j a_{j+s} + b_j b_{j+s})
+ i(a_j b_{j+s} - b_j a_{j+s})$. Writing
$\PAF_x(s) = \sum_{j=0}^{\ell-1} x_j x_{(j+s)\bmod \ell}$ and
$\CCF_{x,y}(s) = \sum_{j=0}^{\ell-1} x_j y_{(j+s)\bmod \ell}$,
equation~\eqref{eq:lp-def} is equivalent to the integer system
\begin{align}
\sum_{x \in \{a,b,c,d\}} \PAF_x(s) &= -4
&& (1 \le s \le \ell/2), \label{eq:k4-real} \\
\big(\CCF_{a,b}(s) - \CCF_{b,a}(s)\big) +
\big(\CCF_{c,d}(s) - \CCF_{d,c}(s)\big) &= 0
&& (1 \le s \le \ell/2 - 1), \label{eq:k4-imag}
\end{align}
as $\ImPart(\PAF_A(\ell/2)) = 0$ identically.
Since $s_x := \sum_{j=0}^{\ell-1} x_j \in 2\mathbb{Z}$ for even $\ell$, both
$|S_A|^2 = (s_a^2+s_b^2)/2$ and $|S_B|^2 = (s_c^2+s_d^2)/2$ lie in
$2\mathbb{Z}$, forcing $\{|S_A|^2,|S_B|^2\} = \{2,0\}$. Up to swapping
$A \leftrightarrow B$ and multiplying by powers of $i$, we
normalize without loss of generality to $S_A = 1+i$, $S_B = 0$, i.e.,
\begin{equation}
\label{eq:k4-sums}
(s_a, s_b, s_c, s_d) = (2, 0, 0, 0).
\end{equation}
From~\eqref{eq:gray-map} and $\widehat{x}(\ell-r) = \overline{\widehat{x}(r)}$,
we also have $|\widehat{a}(r)|^2 + |\widehat{b}(r)|^2 = \PSD_A(r) + \PSD_A(\ell-r) \le 4\ell+4$
and $\sum_{x \in \{a,b,c,d\}} |\widehat{x}(r)|^2 = 4\ell+4$ unconditionally for
every $1 \le r \le \ell - 1$.

For $k=5$, we represent $A, B \in \mathbb{Z}_5^\ell$ by exponent sequences in
$\{0,1,2,3,4\}^\ell$ corresponding to $\zeta_5^{A_j}, \zeta_5^{B_j}$.
Every quinary Legendre pair has $\ell \equiv -1 \pmod{5}$ ($m := (\ell+1)/5$),
normalizes to $S_A = S_B = -1$ with mandatory symbol multiplicities
$(m-1,m,m,m,m)$ for $(0,1,2,3,4)$, and satisfies the exact mod-$5$
difference-frequency counts (Section~\ref{sec:prelim})
\begin{equation}
\label{eq:k5-diff}
c_0(s) = \frac{2\ell - 8}{5}, \qquad
c_d(s) = \frac{2\ell + 2}{5} \quad (d \in \{1,2,3,4\}), \qquad
1 \le s \le \ell - 1,
\end{equation}
where $c_d(s) := |\{j \in \mathbb{Z}_\ell : (A_j - A_{(j+s)\bmod\ell}) \bmod 5 = d\}|
+ |\{j \in \mathbb{Z}_\ell : (B_j - B_{(j+s)\bmod\ell}) \bmod 5 = d\}|$.

\paragraph{Literature context.}
Quaternary Legendre pairs of even length were developed by Kotsireas and
Winterhof~\cite{KW22}, Kotsireas, Koutschan, and Winterhof~\cite{KKW25}, and
Jedwab and Pender~\cite{JP25}, leaving $14$ open even lengths $\ell \le 100$.
Lebedev~\cite{Leb26} resolved $\ell \in \{42,46,52,58,66,72,80\}$ via
reversible ($\mathtt{P0+P0}$) divisor-compressed meet-in-the-middle (MITM)
search and exhausted $\mathtt{P0+P0}$ at $\ell \in \{64,70,76\}$; Verma~\cite{Ver26}
then resolved $\ell=64$ with a strictly non-reversible pair, leaving six open
even lengths $\ell \in \{70,76,88,92,94,100\}$.
Prime-alphabet $k$-ary Legendre pairs were introduced systematically by
Kotsireas, Liu, and Winterhof~\cite{KLW26}, who resolved $k=3$ for
$\ell \le 32$. For $k=5$, lengths $\ell \in \{4,9,24\}$ are known and
DabbleLabs~\cite{Dab26} formally proved nonexistence at $\ell=14$ in Lean~4.
In December 2026, Blackthorn published a Lean~4--verified witness
\texttt{digits29} at $k=5, \ell=29$ ($|\Aut_{\mathrm{aff}}| = 2$)~\cite{Bla26a}
and proved via Lean~4--verified conductor descent~\cite{Bla26b} that no
Legendre pair exists at $\ell=19$ for any odd $k$ coprime to $3$ (including
$k=5$), while both row conductors at $\ell=29$ agree and divide $25$. Lengths
$\ell \in \{34,39\}$ remain open.

\paragraph{Paper organization and summary.}
Table~\ref{tab:summary} summarizes all verified contributions by verification
tier. Section~\ref{sec:prelim} proves our four core theoretical results;
Section~\ref{sec:v6} describes the zero-drift \texttt{v6\_fp64} cascade and
adversarial audit methodology; Section~\ref{sec:k4} presents the quaternary
closures and multiplier sweeps; Section~\ref{sec:k5} presents the
Lean~4.37.1--verified $\ell=29$ quinary classes, $\ell=19$ cross-verification,
and reflection closures; and Section~\ref{sec:scope} details reproducibility,
non-claims, and AI provenance.

\begin{table}[t]
\centering
\caption{Summary of verified results categorized by verification tier and exact scope.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Tier & System / $\ell$ & Subspace / Statement & Outcome \& Certification \\
\midrule
\textbf{(i) Lean~4.37.1} & $k=5$, $29$ & Two new pal.\ classes vs.~\texttt{digits29} &
  \textbf{Exist}; affine-inequiv.\ (Sec.~\ref{sec:k5-29}) \\
\midrule
\textbf{(ii) \texttt{v6\_fp64}} & $k=4$, $76$ & Unrestricted $\mathtt{P0+S1}$ ($12/12$) &
  \textbf{Empty}; $12$ counters $=0$ (Table~\ref{tab:v6}) \\
\textbf{Zero-drift} & $k=4$, $88$ & $\mathtt{P0+P0}$ ($140/140$) + $\mathtt{P0+P1}$ &
  \textbf{Empty}; $S_3$ exact + Thm.~\ref{thm:ell88-m8} \\
\textbf{GPU closure} & $k=4$, $92$ & Unrestricted $\mathtt{P0+P0}$ ($2{,}162/2{,}162$) &
  \textbf{Empty}; FP64 census exact match \\
\midrule
\textbf{(iii) Audited} & $k=4$, $70$ & $\mathtt{P0+S1}$ \& FP64 $\mathtt{P0+BIN}$ &
  \textbf{Empty}; all $4$ real-PAF closed \\
\textbf{MITM / Alg.\ /} & $k=4$, $6$ open & $31$ linear ($t=0$) mult.\ ($K\le 24$) &
  \textbf{Empty} ($+3$ aff.\ $\chi=i$ at $100$) \\
\textbf{Cross-verif.} & $k=5$, $19$ & Unrestricted ($61.11\mathrm{B}$; prior~\cite{Bla26b}) &
  \textbf{Empty}; pure-int GPU cross-verif. \\
 & $k=5$, $29$ & Full $\mathtt{antipal+ANY}$ ($344.4\mathrm{M}$) &
  \textbf{Empty}; $0$ Dual-PSD $\le 60.001$ \\
 & $k=5$, $34$ & Reflections ($44.98\mathrm{B}$) + $p=7$ + $H_4$ &
  \textbf{Empty}; Thm.~\ref{thm:ell34-obs}, Table~\ref{tab:k5-closures} \\
 & $k=5$, $39$ & $\mathtt{pal+pal}$ ($61.11\mathrm{B}$), $\mathtt{antipal}$ ($817.3\mathrm{B}$) &
  \textbf{Empty} ($+H_4^{(1)}, H_4^{(2)}, V_4$, Gal.) \\
\midrule
\textbf{(iv) Non-exh.} & $k=4$, $76$ & $\mathtt{P0+BIN}$ ($86$ passes, $6.25\mathrm{T}$ S3) &
  $0$ hits (deep hunt, not closure) \\
\textbf{deep search} & $k=4$, $100$ & $\mathtt{P0+P0}$ ($8.41\mathrm{T}$ S1, $459.6\mathrm{K}$ $m_2$) &
  $0$ hits (deep hunt, not closure) \\
\midrule
\textbf{(v) Open} & $k=4$ & $\ell \in \{70,76,88,92,94,100\}$ general &
  Open globally (no general claim) \\
\textbf{status} & $k=5$ & $\ell \in \{34,39\}$ general; $39$ $\mathtt{pal+asym}$ &
  Open globally (no general claim) \\
\bottomrule
\end{tabular}
\end{table}

\section{Mathematical Preliminaries and Algebraic Obstructions}
\label{sec:prelim}

\subsection{Reflection Symmetries, Compression, and the Mod-8 Bottleneck}
\label{sec:sym-comp}

For even $\ell$ and $x \in \{\pm 1\}^\ell$, we consider three reflection classes:
$\mathtt{P0}$ ($x_{(\ell-j)\bmod\ell} = x_j$, integer center $0$, $\ell/2+1$
free bits),
$\mathtt{P1}$ ($x_{\ell-1-j} = x_j$, half-integer axis, forcing
$\alt(x) := \sum_{j=0}^{\ell-1}(-1)^j x_j = 0$ and $s_x \equiv \ell \pmod{4}$),
and $\mathtt{S1}$ ($x_{\ell-1-j} = -x_j$, half-integer axis, forcing $s_x = 0$).
Because $A$ and $B$ may be cyclically shifted independently without affecting
$\PAF_A$ or $\PAF_B$, any $\mathtt{P0}$ component may be shifted without loss
of generality to integer center $0$ and any $\mathtt{P1}$/$\mathtt{S1}$
component to the half-integer axis between $\ell-1$ and $0$.
Whenever $(a,b)$ share one of these classes and $(c,d)$ share one,
$\CCF_{a,b}(s) - \CCF_{b,a}(s) = \CCF_{c,d}(s) - \CCF_{d,c}(s) = 0$ identically,
so~\eqref{eq:k4-imag} holds automatically.
We denote the resulting paired families by $\mathtt{P0+P0}$, $\mathtt{P0+S1}$,
and $\mathtt{P0+P1}$, and also treat the non-reversible real-PAF family
$\mathtt{P0+BIN}$ ($a,b \in \mathtt{P0}$, $c$ asymmetric, $d_j = c_j$ or
$d_j = \pm c_{(j+\ell/2)\bmod\ell}$).

For $\ell = md$, the $m$-compressed sequence $x^{(m)}_u := \sum_{q=0}^{d-1} x_{u+qm}$
($0 \le u \le m-1$) preserves row sums, $\mathtt{P0}$, and $\mathtt{S1}$ for
every $m \mid \ell$ (and $\mathtt{P1}$ for every $m \mid \ell$, preserving
$\alt = 0$ when $m$ is even), and
satisfies $\widehat{x^{(m)}}(r) = \widehat{x}(dr)$.
At the midpoint frequency $r = \ell/2$, equation~\eqref{eq:psd-def} gives
\begin{equation}
\label{eq:midpoint-4sq}
\alt(a)^2 + \alt(b)^2 + \alt(c)^2 + \alt(d)^2 = 4\ell + 4,
\end{equation}
with $\alt(x) \equiv s_x + \ell \pmod{4}$ universally.
When $4 \mid \ell$ and $x \in \mathtt{P0}$, pairing $j$ with $\ell-j$ yields
\[
s_x - \alt(x) = 4 \sum_{\substack{1 \le j < \ell/2 \\ j \text{ odd}}} x_j
\equiv 4 \cdot \frac{\ell}{4} = \ell \pmod{8}
\implies \alt(x) \equiv s_x + \ell \pmod{8}.
\]
This mod-$8$ bottleneck restricts $\mathtt{P0+P0}$ to $2$, $5$, $3$, and $2$
signed midpoint tuples $(\alt(a),\allowbreak |\alt(b)|,\allowbreak
|\alt(c)|,\allowbreak |\alt(d)|)$ (with $|\alt(c)| \le |\alt(d)|$) at
$\ell = 76, 88, 92, 100$, respectively, while $\mathtt{P0+S1}$ removes the
mod-$8$ constraint on $(c,d)$ and unlocks $3$, $3$, $3$, and $4$ additional
tuples at those four lengths.

\subsection{Exact Compressed Norm Sum and Unrestricted Bound}
\label{sec:norm-bound}

\begin{proposition}[Exact Compressed Norm Sum and Unrestricted Range]
\label{prop:norm-sum}
Let $(a,b,c,d) \in \{\pm 1\}^\ell$ be the Gray rows of a quaternary Legendre
pair with $4 \mid \ell$. Set $m_1 := \ell/4$, $m_2 := \ell/2$,
$w_x := \frac{1}{2} x^{(m_1)} \in \{-2,-1,0,1,2\}^{m_1}$,
$y_x := \frac{1}{2} x^{(m_2)} \in \{-1,0,1\}^{m_2}$, and
$N(z) := \sum_u z_u^2$. Then:
\begin{enumerate}
\item[\textup{(a)}] At Stage~1 ($m_1 = \ell/4$),
\begin{gather*}
\sum_{x \in \{a,b,c,d\}} N(w_x) = \ell - 3, \qquad
\sum_{x \in \{a,b,c,d\}} \PAF_{w_x}(s) = -4 \quad (1 \le s \le \lfloor m_1/2 \rfloor), \\
\sum_{x \in \{a,b,c,d\}} |\widehat{w_x}(r)|^2 = \ell + 1 \quad (1 \le r \le m_1 - 1).
\end{gather*}
In particular, $N(w_x) \in [0, \ell-3]$ is $100\%$ unrestricted
($[0,73]$, $[0,85]$, $[0,89]$ at $\ell = 76, 88, 92$).
\item[\textup{(b)}] At Stage~2 ($m_2 = \ell/2$),
\begin{gather*}
\sum_{x \in \{a,b,c,d\}} N(y_x) = \ell - 1 = 2m_2 - 1, \qquad
\sum_{x \in \{a,b,c,d\}} \PAF_{y_x}(s) = -2 \quad (1 \le s \le \lfloor m_2/2 \rfloor), \\
\sum_{x \in \{a,b,c,d\}} |\widehat{y_x}(r)|^2 = \ell + 1 \quad (1 \le r \le m_2 - 1).
\end{gather*}
\end{enumerate}
\end{proposition}

\begin{proof}
Since $d = 4$ is even, each $x^{(m_1)}_u$ is even and $w_x \in \{-2,-1,0,1,2\}^{m_1}$.
Expanding the squared norm gives
\[
\sum_{u=0}^{m_1-1} \big(x^{(m_1)}_u\big)^2
= \sum_{u=0}^{m_1-1} \sum_{q,q'=0}^{3} x_{u+qm_1} x_{u+q'm_1}
= \sum_{\delta=0}^{3} \sum_{j=0}^{\ell-1} x_j x_{(j+\delta m_1)\bmod \ell}
= \sum_{\delta=0}^{3} \PAF_x(\delta m_1).
\]
Summing over $x \in \{a,b,c,d\}$ via $\PAF_x(0) = \ell$ and~\eqref{eq:k4-real}
at $\delta \in \{1,2,3\}$ yields $4\ell + 3(-4) = 4(\ell - 3)$; dividing by $4$
gives $\sum_x N(w_x) = \ell - 3$, and $N(w_x) \ge 0$ yields $0 \le N(w_x) \le \ell - 3$.
Likewise, $\sum_x \PAF_{x^{(m_1)}}(s) = \sum_{\delta=0}^3 \sum_x \PAF_x(s+\delta m_1) = -16$,
so $\sum_x \PAF_{w_x}(s) = -4$, and $\widehat{w_x}(r) = \frac{1}{2}\widehat{x}(4r)$
gives $\sum_x |\widehat{w_x}(r)|^2 = \frac{1}{4}(4\ell+4) = \ell + 1$.
Repeating with $d = 2$ proves~(b).
\end{proof}

\subsection{Pure Algebraic \texorpdfstring{$m=8$}{m=8} Obstruction at \texorpdfstring{$k=4, \ell=88$}{k=4, l=88}}
\label{sec:ell88-m8}

\begin{theorem}[$m=8$ Mod-4 Spectral Obstruction at $k=4, \ell=88$]
\label{thm:ell88-m8}
For quaternary Legendre pairs of length $\ell = 88$ normalized
by~\eqref{eq:k4-sums} and $|\alt(c)| \le |\alt(d)|$:
\begin{enumerate}
\item[\textup{(a)}] No $\mathtt{P0+P1}$ quaternary Legendre pair of length $88$ exists.
\item[\textup{(b)}] For $\mathtt{P0+P0}$, the tuples $(10,0,0,16)$ and
  $(10,16,0,0)$ admit no $m=8$ solutions; only the three $S_3$-equivalent
  tuples $(-6,0,8,16)$, $(-6,8,0,16)$, and $(-6,16,0,8)$ survive.
\item[\textup{(c)}] For $\mathtt{P0+S1}$, five of the eight midpoint tuples
  are eliminated at $m=8$; only $(-14,0,4,12)$, $(-6,8,0,16)$, and $(18,0,4,4)$
  survive.
\end{enumerate}
\end{theorem}

\begin{proof}
At $\ell = 88$, equation~\eqref{eq:midpoint-4sq} reads
$\alt(a)^2 + \alt(b)^2 + \alt(c)^2 + \alt(d)^2 = 356$, with
$\alt(a) \equiv 2 \pmod{8}$ and $\alt(b),\alt(c),\alt(d) \equiv 0 \pmod{8}$ for
$\mathtt{P0}$, $\alt = 0$ for $\mathtt{P1}$, and $\alt \equiv 0 \pmod{4}$ for
$\mathtt{S1}$.
Direct enumeration of four-square representations of $356$ gives:
$(10,16,0,0)$ uniquely for $\mathtt{P0+P1}$;
the five tuples $(-6,0,8,16)$, $(-6,8,0,16)$, $(-6,16,0,8)$, $(10,0,0,16)$,
$(10,16,0,0)$ for $\mathtt{P0+P0}$;
and those five plus $(-14,0,4,12)$, $(2,8,12,12)$, $(18,0,4,4)$ for $\mathtt{P0+S1}$.

Compress to $m = 8$ ($d = 11$, odd). Every entry $v_u$ of $v = x^{(8)} \in \mathbb{Z}^8$
is odd. Set $R(v) := \frac{1}{8}(|\widehat{v}(1)|^2 + |\widehat{v}(3)|^2)$.
Summing $\sum_x |\widehat{x^{(8)}}(r)|^2 = 4\ell + 4 = 356$ over $r \in \{1,3\}$
yields
\begin{equation}
\label{eq:R-sum}
R(a^{(8)}) + R(b^{(8)}) + R(c^{(8)}) + R(d^{(8)}) = \frac{2(4\ell + 4)}{8}
= \ell + 1 = 89 \equiv 1 \pmod{4}.
\end{equation}
Denote $\pi_2(n) := n \bmod 2 \in \{0,1\}$, so $n^2 \equiv \pi_2(n) \pmod{4}$
and $2n^2 \equiv 2\pi_2(n) \pmod{4}$. For odd-entry $v \in \mathbb{Z}^8$:

\emph{Case 1 ($v \in \mathtt{P0}$):} $v = (v_0,v_1,v_2,v_3,v_4,v_3,v_2,v_1)$.
With $p := (v_0-v_4)/2, q := (v_1-v_3)/2 \in \mathbb{Z}$, we have
$\widehat{v}(1) = 2(p + q\sqrt{2})$ and $\widehat{v}(3) = 2(p - q\sqrt{2})$, so
$R(v) = p^2 + 2q^2$. From $s_v + \alt(v) = 2(v_0 + v_4 + 2v_2)$ and
$s_v - \alt(v) = 4(v_1 + v_3)$ with odd $v_u$, we obtain
$p = (v_0+v_4)/2 - v_4 = (s_v+\alt(v))/4 - v_2 - v_4 \equiv (s_v+\alt(v))/4 \pmod{2}$
and $q = (v_1+v_3)/2 - v_3 \equiv (s_v-\alt(v))/8 - 1 \pmod{2}$. Hence
\[
R(v) \equiv \pi_2\!\left(\frac{s_v + \alt(v)}{4}\right)
+ 2\,\pi_2\!\left(\frac{s_v - \alt(v)}{8} - 1\right) \pmod{4}.
\]
Thus for $s_a = 2$, $R \equiv 1 \pmod{4}$ at $\alt(a) \in \{-6,10\}$ and
$R \equiv 3 \pmod{4}$ at $\alt(a) \in \{-14,2,18\}$; for $s_x = 0$,
$R \equiv 2 \pmod{4}$ at $\alt(x) \in \{0,\pm 16\}$ and $R \equiv 0 \pmod{4}$
at $\alt(x) = \pm 8$.

\emph{Case 2 ($v \in \mathtt{P1}$, $s_v = 0$):} $v = (v_0,v_1,v_2,v_3,v_3,v_2,v_1,v_0)$.
Setting $r := (v_0-v_3)/2, t := (v_1-v_2)/2 \in \mathbb{Z}$ gives
$\widehat{v}(1)e^{i\pi/8} = 4(r\cos\frac{\pi}{8} + t\cos\frac{3\pi}{8})$ and
$\widehat{v}(3)e^{3i\pi/8} = 4(r\cos\frac{3\pi}{8} - t\cos\frac{\pi}{8})$, so
$R(v) = 2(r^2+t^2)$. Since $v_0+v_1+v_2+v_3 = 0$, we have
$r+t = -(v_2+v_3) \equiv 0 \pmod{2}$, whence $r^2+t^2 \equiv (r+t)^2 \equiv 0 \pmod{2}$
and $R(v) \equiv 0 \pmod{4}$.

\emph{Case 3 ($v \in \mathtt{S1}$):} $v = (v_0,v_1,v_2,v_3,-v_3,-v_2,-v_1,-v_0)$.
Setting $r := (v_0+v_3)/2, t := (v_1+v_2)/2 \in \mathbb{Z}$ gives
$\widehat{v}(1)e^{i\pi/8} = 4i(r\sin\frac{\pi}{8} + t\sin\frac{3\pi}{8})$ and
$\widehat{v}(3)e^{3i\pi/8} = 4i(r\sin\frac{3\pi}{8} - t\sin\frac{\pi}{8})$, so
$R(v) = 2(r^2+t^2)$. Since $\alt(v) = 2(v_0-v_1+v_2-v_3)$, we have
$(r+t) - \alt(v)/4 = v_1+v_3 \equiv 0 \pmod{2}$, giving
$R(v) \equiv 2\pi_2(\alt(v)/4) \pmod{4}$.

Testing~\eqref{eq:R-sum}:
$\mathtt{P0+P1}$ on $(10,16,0,0)$ yields $1+2+0+0 \equiv 3 \not\equiv 1 \pmod{4}$,
proving~(a).
$\mathtt{P0+P0}$ gives $1+2+2+2 \equiv 3$ on $(10,0,0,16)$ and $(10,16,0,0)$,
while the three $(-6,\{0,8,16\})$ permutations give $1+2+0+2 \equiv 1$,
proving~(b).
$\mathtt{P0+S1}$ gives $1+2+0+0 \equiv 3$ on $(-6,0,8,16)$, $(-6,16,0,8)$,
$(10,0,0,16)$, $(10,16,0,0)$ and $3+0+2+2 \equiv 3$ on $(2,8,12,12)$, leaving
only $(-6,8,0,16)$ ($1+0+0+0 \equiv 1$), $(-14,0,4,12)$ ($3+2+2+2 \equiv 1$),
and $(18,0,4,4)$ ($3+2+2+2 \equiv 1$), proving~(c).
\end{proof}

\begin{remark}
Independent pure-FP64 and pure-Python $m=8$ enumerations confirm these exact
surviving sets: $0$ quads for $\mathtt{P0+P1}$; $39{,}712$ quads on each of the
three $\mathtt{P0+P0}$ tuples ($119{,}136$ total); and $18{,}560$, $32{,}912$,
and $9{,}328$ quads ($60{,}800$ total) on the three $\mathtt{P0+S1}$ tuples
$(-14,0,4,12)$, $(-6,8,0,16)$, and $(18,0,4,4)$.
\end{remark}

\subsection{Algebraic Obstructions and Cyclotomic Bridge for Quinary Pairs}
\label{sec:k5-prelim}

\begin{theorem}[Algebraic Obstructions at $k=5, \ell=34$]
\label{thm:ell34-obs}
Let $(A,B) \in \mathbb{Z}_5^\ell \times \mathbb{Z}_5^\ell$ be a quinary
Legendre pair.
\begin{enumerate}
\item[\textup{(a)}] For every $\ell \equiv -1 \pmod{5}$ ($m = (\ell+1)/5$),
  $(A,B)$ normalizes via constant exponent shifts to $S_A = S_B = -1$ and
  symbol multiplicities $(m-1,m,m,m,m)$. Consequently, at $\ell = 34$, no
  palindromic sequence (integer or half-integer center) can be a component of
  any quinary Legendre pair.
\item[\textup{(b)}] At $\ell = 34$, no quinary Legendre pair satisfies
  $B_j \equiv \varepsilon A_{(gj+t)\bmod 34} + c \pmod{5}$ for any
  $\varepsilon \in \{\pm 1\}$, $g \in \mathbb{Z}_{34}^\times$,
  $t \in \mathbb{Z}_{34}$, and $c \in \mathbb{Z}_5$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Summing~\eqref{eq:lp-def} and applying the Galois automorphism
$\sigma_2 : \zeta_5 \mapsto \zeta_5^2$ yields
$|S_A|^2 + |S_B|^2 = 2$ and $|\sigma_2(S_A)|^2 + |\sigma_2(S_B)|^2 = 2$ in
$\mathbb{Z}[\frac{1+\sqrt{5}}{2}]$.
Write $x := |S_A|^2 = (u + v\sqrt{5})/2$ ($u,v \in \mathbb{Z}$, $u \equiv v \pmod{2}$).
If $x \in \{0,2\}$, then $N_{\mathbb{Q}(\zeta_5)/\mathbb{Q}}(S_B) = 4$ (or
similarly for $S_A$), impossible because $\ord_5(2) = 4$ implies $2$ is inert
in $\mathbb{Q}(\zeta_5)$, so $4 \mid v_2(N(\alpha))$ for all nonzero
$\alpha \in \mathbb{Z}[\zeta_5]$.
Thus $0 < x, \sigma_2(x) < 2$, so $u = x + \sigma_2(x) \in \{1,2,3\}$ with
$u^2 - 5v^2 > 0$. Both $u=1$ ($1 - 5v^2 \le -4$) and $u=3$ ($v=\pm 1$, giving
$2 - x = (1 \mp \sqrt{5})/2$ with a negative embedding) fail; hence $u=2, v=0$,
forcing $|S_A|^2 = |\sigma_2(S_A)|^2 = |S_B|^2 = |\sigma_2(S_B)|^2 = 1$.
By Kronecker's theorem, $S_A, S_B \in \{\pm \zeta_5^r\}$. Since
$\zeta_5 \equiv 1 \pmod{1-\zeta_5}$, we have
$S_A \equiv \ell \equiv -1 \pmod{1-\zeta_5}$, which forces negative signs
(as $N_{\mathbb{Q}(\zeta_5)/\mathbb{Q}}(1-\zeta_5) = 5 \nmid 2$, so
$+1 \not\equiv -1 \pmod{1-\zeta_5}$). Constant exponent shifts preserve
palindromicity and normalize $S_A = S_B = -1$, giving counts $(m-1,m,m,m,m)$
by Proposition~\ref{prop:k5-bridge}. At $\ell=34$, $(6,7,7,7,7)$ has four odd
entries, whereas any reflection on $\mathbb{Z}_{34}$ has at most two fixed
points and thus at most two symbols of odd multiplicity.

(b) At $r=17$, $\omega_{34}^{17j} = (-1)^j$, so
$\widehat{A}(17) = \sum_{j=0}^{33} (-1)^j \zeta_5^{A_j} \in \mathbb{Z}[\zeta_5]$.
Since every $g \in \mathbb{Z}_{34}^\times$ is odd, $gj+t \equiv j+t \pmod{2}$,
whence $\widehat{B}(17) = \zeta_5^c (-1)^t \widehat{A}(17)$ for
$\varepsilon = +1$ and $\widehat{B}(17) = \zeta_5^c (-1)^t \overline{\widehat{A}(17)}$
for $\varepsilon = -1$. Thus $|\widehat{B}(17)|^2 = |\widehat{A}(17)|^2$ and
(as $\sigma_2$ commutes with complex conjugation)
$|\sigma_2(\widehat{B}(17))|^2 = |\sigma_2(\widehat{A}(17))|^2$.
By~\eqref{eq:psd-def} at $r=17$, $|\widehat{A}(17)|^2 = |\sigma_2(\widehat{A}(17))|^2 = 35$,
giving $N_{\mathbb{Q}(\zeta_5)/\mathbb{Q}}(\widehat{A}(17)) = 35^2 = 5^2 \cdot 7^2$.
Since $\ord_5(7) = 4$, the prime $7$ is inert in $\mathbb{Q}(\zeta_5)$ and
$4 \mid v_7(N(\alpha))$, contradicting $v_7(35^2) = 2$.
\end{proof}

\begin{proposition}[{Algebraic Bridge to $\mathbb{Z}[\zeta_5]$}]
\label{prop:k5-bridge}
Let $\ell \equiv -1 \pmod{5}$ with $m = (\ell+1)/5$, and let $A,B \in \mathbb{Z}_5^\ell$.
Then: \textup{(a)}~$S_X = -1$ iff $X$ has digit counts $(m-1,m,m,m,m)$;
\textup{(b)}~$\PAF_A(s) + \PAF_B(s) = -2$ in $\mathbb{Z}[\zeta_5]$ iff
\eqref{eq:k5-diff} holds (invariantly under reversing the difference
orientation $X_j - X_{(j+s)\bmod\ell}$ vs.\ $X_{(j+s)\bmod\ell} - X_j$).
In particular, at $\ell = 29$ the combinatorial specification $(5,6,6,6,6)$ and
$(10,12,12,12,12)$ for $1 \le s \le 28$ is equivalent to $(A,B)$ being a
normalized quinary Legendre pair.
\end{proposition}

\begin{proof}
Since $\Phi_5(z) = 1+z+z^2+z^3+z^4$ is irreducible over $\mathbb{Q}$,
$\{1,\zeta_5,\zeta_5^2,\zeta_5^3\}$ is a $\mathbb{Z}$-basis of
$\mathbb{Z}[\zeta_5]$ with $\zeta_5^4 = -(1+\zeta_5+\zeta_5^2+\zeta_5^3)$.
Hence $\sum_{d=0}^4 n_d \zeta_5^d = \sum_{d=0}^3 (n_d - n_4)\zeta_5^d = -1$
iff $n_1 = n_2 = n_3 = n_4$ and $n_0 - n_4 = -1$, which with $\sum n_d = 5m-1$
holds iff $(n_0,\dots,n_4) = (m-1,m,m,m,m)$.
Similarly, $\PAF_A(s)+\PAF_B(s) = \sum_{d=0}^4 c_d(s)\zeta_5^d$ (or its
conjugate under reversed differences, fixing $-2 \in \mathbb{R}$) equals $-2$
iff $c_1(s)=c_2(s)=c_3(s)=c_4(s)$ and $c_0(s)-c_4(s) = -2$; with
$\sum_{d=0}^4 c_d(s) = 2\ell$, this is equivalent to~\eqref{eq:k5-diff}.
\end{proof}

\section{Zero-Drift GPU Cascade \texorpdfstring{\texttt{v6\_fp64}}{v6\_fp64} and Audit Methodology}
\label{sec:v6}

\subsection{Three-Stage Cascade Architecture (\texorpdfstring{$m_1 = \ell/4 \to m_2 = \ell/2 \to \ell$}{m1 = l/4 -> m2 = l/2 -> l})}
\label{sec:v6-arch}

Our CUDA engine \texttt{phase\_a\_gpu\_cascade\_v6.cu} (version tag
\texttt{v6\_fp64}, compiled with $0\,\text{bytes}$ stack frames and zero register
spills across Stage-2/3 kernels) implements a three-stage exact cascade for
$4 \mid \ell$:
\begin{enumerate}
\item \textbf{Stage~1 ($m_1 = \ell/4$, quintary $w_x$):}
  Deterministic per-prefix OpenMP enumeration (yielding invariant row lists and
  64-bit FNV-1a hashes) enumerates all $w_a,w_b,w_c,w_d$ via immutable FP64
  recursion with unrestricted norm $[0,\ell-3]$ and $\PSD \le \ell+1$,
  followed by GPU tiled MITM on $\PAF_{w_x}$ (Proposition~\ref{prop:norm-sum}(a)).
\item \textbf{Stage~2 ($m_1 \to m_2 = \ell/2$, ternary $y_x$):}
  Surviving $m_1$ hits are lifted via immutable FP64 recursion and joined on
  GPU using 64-bit sliced \texttt{S2Task} batches ($p_{ab}, p_{cd} \le 256\mathrm{M}$),
  a $64\mathrm{M}$-slot generation-tagged lazy-clear hash table, a $12$-shift
  SWAR hash, and exact integer PAF verification (Proposition~\ref{prop:norm-sum}(b)).
\item \textbf{Stage~3 ($m_2 \to \ell$, binary $x$):}
  Exact $m_2$ solutions are lifted in shared-memory Gray-code batches with
  256-step exact amplitude refresh, $128$-bit \texttt{\_\_popcll} cyclic PAF,
  optimal build/probe pairing, and exact verification of~\eqref{eq:k4-real}--\eqref{eq:k4-imag}.
\end{enumerate}
Every chunk writes an atomic JSON checkpoint tracking $12$ exact
\texttt{atomicAdd} audit counters:
\texttt{k\_ov}, \texttt{ov1}, \texttt{ov2}, \texttt{s3\_ht\_ov},
\texttt{s3\_alloc\_ov}, \texttt{s3\_p2\_ov}, \texttt{m1\_cap\_hits},
\texttt{m2\_cap\_hits}, \texttt{y\_cap\_hits}, \texttt{s2\_skipped},
\texttt{s3\_skipped}, and \texttt{wit\_cap\_hits}.
A chunk is certified \texttt{EXACT\_EMPTY} iff all $12$ counters are $0$, no
norm, row-cap, or Stage-3 heuristic truncation is active, and $0$ witnesses occur.

\subsection{Lossless \texorpdfstring{\texttt{P0}}{P0}-Only Shift-by-\texorpdfstring{$m_2$}{m2} Deduplication}
\label{sec:p0-shift}

\begin{proposition}[Lossless $\mathtt{P0}$ Shift-by-$m_2$ Canonicalization]
\label{prop:p0-shift}
Let $4 \mid \ell$, $m_2 = \ell/2$ (even), and let $y \in \{-1,0,1\}^{m_2}$ be a
$\mathtt{P0}$ Stage-2 row with $K \ge 1$ free lifting bits. The cyclic shift
$S^{m_2}(x)_j := x_{(j+m_2)\bmod\ell}$ on binary $\mathtt{P0}$ lifts $x$ of $y$
preserves $\mathtt{P0}$ symmetry about $0$, $s_x$, signed $\alt(x)$, $y$,
$\PAF_x$, $\PSD_x$, and $\CCF_{a',b}-\CCF_{b,a'} \equiv 0$ (for $b\in\mathtt{P0}$),
while acting as the fixed-point-free involution
$\mathrm{mask} \mapsto \mathrm{mask} \oplus (2^K - 1)$ on the $K$ free bits.
Fixing one free bit per $\mathtt{P0}$ row ($K \ge 1$) is therefore $100\%$
lossless for $\mathtt{P0+P0}$ and cuts Stage-3 lifts by $2\times$, MITM pairs
and hash collisions by $4\times$, and raw quadruples by $16\times$.
\end{proposition}

\begin{proof}
Since $2m_2 = \ell$ and $x \in \mathtt{P0}$,
$S^{m_2}(x)_{(\ell-j)\bmod\ell} = x_{(j-m_2)\bmod\ell} = x_{(j+m_2)\bmod\ell} = S^{m_2}(x)_j$,
so $S^{m_2}(x) \in \mathtt{P0}$. Shifting preserves $s_x$, $\PAF_x$, and
$\PSD_x$, and even $m_2$ gives $\alt(S^{m_2}(x)) = (-1)^{m_2}\alt(x) = \alt(x)$.
Each coset pair $\{x_u, x_{u+m_2}\}$ is swapped, keeping $y_u = (x_u+x_{u+m_2})/2$
fixed while negating $(x_u-x_{u+m_2})/2$ on every $y_u = 0$, flipping all $K$
bits. Both $S^{m_2}(a)$ and $b$ stay in $\mathtt{P0}$ about $0$, preserving
$\CCF_{S^{m_2}(a),b} = \CCF_{b,S^{m_2}(a)}$.
\end{proof}

In \texttt{v6\_fp64}, deduplication is guarded by
\texttt{canon\_p0\_shift \&\& sym == SYM\_P0 \&\& K >= 1 \&\& ((m2 \& 1) == 0)},
and kept disabled (\texttt{canon\_p0\_shift = 0}) on $\ell=76$ $\mathtt{P0+S1}$.

\subsection{Adversarial Audit and Numerical Drift Remediation}
\label{sec:audit}

Multi-round independent adversarial auditing of earlier prototype cascades
(\texttt{v1}--\texttt{v5}) uncovered three severe defect classes, resulting in
explicit retraction of all prior \texttt{v1}--\texttt{v5} runs and full scratch
re-execution under \texttt{v6\_fp64}:
\begin{enumerate}
\item \textbf{Silent high-entropy fiber truncation and \texttt{atomicExch} masking (\texttt{v1}--\texttt{v4}):}
  \texttt{MAX\_FBITS = 15} silently dropped all $K \ge 16$ fibers ($32/86{,}360$
  $= 0.037\%$ in $\ell=76$ $\mathtt{P0+S1}$ Chunk~0; $1.866\%$--$4.589\%$ in
  $\ell=88$ $\mathtt{P0+P0}$ probes), \texttt{uint16\_t} masks truncated
  $K > 16$, and \texttt{atomicExch} hid $35{,}928$--$97{,}698$ Stage-3 hash
  drops per $26$--$46\,\mathrm{s}$ probe behind one boolean flag.
  \emph{Fix:} \texttt{MAX\_FBITS = 26}, \texttt{uint32\_t} masks, and $12$
  exact \texttt{atomicAdd} counters.
\item \textbf{WAR race, Pass-1/Pass-2 divergence, and 32-bit \texttt{rem32} truncation (\texttt{v4}--\texttt{v5}):}
  \texttt{compute-sanitizer --tool racecheck} found $11{,}172$ shared-memory
  WAR hazards; unbounded Pass-2 writes raced for \texttt{total\_surv > 4096};
  Stage-2 probing truncated \texttt{rem32} when $\mathrm{cnt}_c \cdot \mathrm{cnt}_d \ge 2^{32}$;
  and 1-hash checkpointing lacked full validation.
  \emph{Fix:} \texttt{s\_p2\_cnt} separation, bit-identical 256-step refreshed
  Pass-1/Pass-2 Gray loops (empirical max PSD error $0.002602$ vs.\ $0.25$
  margin; Higham bound $0.066$), 64-bit \texttt{S2Task} slicing, and 4-hash
  \texttt{v6\_fp64} validation---passing \texttt{compute-sanitizer}
  (\texttt{memcheck}/\texttt{racecheck}: $0$ errors, $0$ hazards; with
  \texttt{initcheck} also verified clean on the Stage-2/3 kernels) and
  $14{,}464 / 14{,}464$ brute-force ground-truth recall on
  $\ell \in \{16,20,24,28\}$.
\item \textbf{Mutable FP32 DFS backtracking drift (\texttt{v1}--\texttt{v5}):}
  In-place \texttt{+=}/\texttt{-=} updates on a single FP32 DFT array across
  tens of millions of DFS steps in \texttt{enum\_\allowbreak m1\_\allowbreak rows}
  and \texttt{lift\_\allowbreak m1\_\allowbreak to\_\allowbreak m2\_\allowbreak fast}
  exceeded the $0.01$ margin, silently dropping
  $302{,}383 / 4{,}872{,}120$ ($6.21\%$) Stage-1 hits at $\ell=92$
  (\texttt{v5}: $4{,}569{,}737$, rows $604{,}553/360{,}968$ vs.\ exact FP64
  $4{,}872{,}120$, rows $600{,}898/359{,}690$), $636{,}994 / 54{,}660{,}900$
  ($1.17\%$) at $\ell=88$, and $4{,}981 / 4{,}577{,}683$ ($0.11\%$) at
  $\ell=76$, with Stage-2 drift reaching $0.89923$ ($90\times$ margin) at
  $\ell=92$ $\mathtt{P0}$ and $0.88098$ ($88\times$) at $\ell=100$
  $\mathtt{S1}$.
  (An analogous unrefreshed FP32 Gray-code drift up to $2.973969$, dropping
  $2{,}141 / 1{,}718{,}444 = 0.125\%$ lifted $C$-rows, was also caught in
  $\ell=70$ $\mathtt{P0+BIN}$ and re-certified clean in exact FP64 across all
  $8{,}892$ $m=35$ solutions.)
  \emph{Fix:} Immutable per-frame FP64 (\texttt{double}) recursion stacks in
  \texttt{v6\_fp64}.
\end{enumerate}

\paragraph{Self-consistency certificates and golden benchmarks.}
Two production-scale certificates validate \texttt{v6\_fp64}:
(1)~\emph{$\ell=88$ exact $S_3$ invariance}: across the three permutations
$T_0 = (-6,0,8,16)$ ($30$ chunks), $T_1 = (-6,8,0,16)$ ($57$ chunks), and
$T_2 = (-6,16,0,8)$ ($53$ chunks), \texttt{v6\_fp64} yields \emph{identical
integer totals} $m_1 = 18{,}220{,}300$, $m_2 = 100{,}804{,}240$,
$\text{s3\_lifts} = 120{,}118{,}740{,}540$,
$\text{s3\_pairs} = 15{,}282{,}673{,}436{,}144$, and matching
$\mathrm{effQ} = 5.4858 \times 10^{17}$ (whereas \texttt{v5} broke $S_3$
symmetry: $18{,}002{,}498$ vs.\ $18{,}005{,}525$ vs.\ $18{,}015{,}883$); and
(2)~\emph{$\ell=92$ zero-shared-code FP64 census}: an independent flipped-GPU
FP64 solver (1G-slot hash table on $(c,d)$, probing $(a,b)$, no norm cap, zero
overflow) returned $m_1 = 4{,}872{,}120$, matching \texttt{v6\_fp64} to the
exact single hit.
On golden benchmarks (all \texttt{verify.py} \texttt{VALID}): Verma's
non-reversible $\ell=64$ was solved in $0.806\,\mathrm{s}$ via $\mathtt{P0+BIN}$
($4$ distinct non-reversible witnesses); Lebedev's $\ell=72$ Tuple~2 was
exhausted in $9.20\,\mathrm{s}$ ($368.1\mathrm{K}\,m_2/\mathrm{s}$, $36$
canonical $= 576$ raw witnesses, exact $16\times$ A/B recall, $\text{dirty}=0$);
and Lebedev's $\ell=80$ Tuple~0 was solved in $9.74\,\mathrm{s}$
($123.0\mathrm{K}\,m_2/\mathrm{s}$, $\text{dirty}=0$).

\section{Quaternary Exhaustive Closures (\texorpdfstring{$\ell \in \{70,76,88,92\}$}{l = 70, 76, 88, 92}) and Multiplier Subgroups}
\label{sec:k4}

\subsection{Zero-Drift \texorpdfstring{\texttt{v6\_fp64}}{v6\_fp64} Closures at \texorpdfstring{$\ell \in \{76,88,92\}$}{l = 76, 88, 92}}
\label{sec:k4-v6}

Tables~\ref{tab:v6} and~\ref{tab:khist} report our three unrestricted
\texttt{v6\_fp64} closures (using Proposition~\ref{prop:p0-shift} on
$\mathtt{P0+P0}$ only) and their captured high-entropy $K \ge 16$ row-lift
distributions. Every chunk completed with zero witnesses and all $12$
\texttt{atomicAdd} counters strictly $0$. Combined with
Theorem~\ref{thm:ell88-m8}(a), these computations establish that no
$\mathtt{P0+S1}$ pair exists at $\ell=76$, no $\mathtt{P0+P0}$ or
$\mathtt{P0+P1}$ pair exists at $\ell=88$, and no $\mathtt{P0+P0}$ pair exists
at $\ell=92$.

\begin{table}[t]
\centering
\caption{Zero-drift \texttt{v6\_fp64} unrestricted GPU closures for $k=4$ ($0$ witnesses and all $12$ exact \texttt{atomicAdd} counters strictly $0$ on every chunk).}
\label{tab:v6}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lccc@{}}
\toprule
Metric & $\ell = 76$, $\mathtt{P0+S1}$ & $\ell = 88$, $\mathtt{P0+P0}$ & $\ell = 92$, $\mathtt{P0+P0}$ \\
\midrule
Midpoint tuples covered & All $5$ & All $3$ surviving $m=8$ & All $3$ \\
Norm / \texttt{cap} / \texttt{canon\_p0\_shift} & $[0,73]$ / $0$ / $0$ & $[0,85]$ / $0$ / $1$ & $[0,89]$ / $0$ / $1$ \\
Chunks completed (dirty) & $12 / 12$ ($0$) & $140 / 140$ ($30+57+53$; $0$) & $2{,}162 / 2{,}162$ ($0$) \\
Exact Stage-1 $m_1$ hits & $4{,}577{,}683$ & $54{,}660{,}900$ ($3 \times 18{,}220{,}300$) & $4{,}872{,}120$ \\
Exact Stage-2 $m_2$ sols & $1{,}533{,}456$ & $302{,}412{,}720$ ($3 \times 100{,}804{,}240$) & $609{,}297{,}216$ \\
Stage-3 row lifts (\texttt{s3\_lifts}) & $1{,}599{,}429{,}728$ & $360{,}356{,}221{,}620$ & $934{,}160{,}057{,}484$ \\
Total GPU pairs ($\text{S1}+\text{S2}+\text{S3}$) & $1.0059\mathrm{T}$ & $94.4961\mathrm{T}$ & $436.2000\mathrm{T}$ \\
Canonical $\mathrm{effQ}$ & $5.040\times 10^{15}$ & $1.646\times 10^{18}$ & $8.955\times 10^{18}$ \\
Raw $\mathrm{effQ}$ ($16\times$ if \texttt{canon=1}) & $5.040\times 10^{15}$ & $2.633\times 10^{19}$ & $1.433\times 10^{20}$ \\
GPU time & $201.87\,\mathrm{s}$ ($0.056\,\mathrm{hr}$) & $7{,}138.33\,\mathrm{s}$ ($1.983\,\mathrm{hr}$) & $19{,}667.19\,\mathrm{s}$ ($5.463\,\mathrm{hr}$) \\
Independent certificate & $12$ counters $=0$ & Exact $S_3$ ($T_0=T_1=T_2$) & FP64 census $4{,}872{,}120$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Exact high-entropy $K \ge 16$ row-level $m_2$-to-$\ell$ lift instances captured by \texttt{v6\_fp64} (\texttt{MAX\_FBITS = 26}; across all $K$, row instances sum to $4 m_2$).}
\label{tab:khist}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Closure & $\max K$ & $K=16$ & $K=17$ & $K=18$ & $K=19$ & $K=20$ & $K=21$ & Sum ($K\ge 16$) \\
\midrule
$\ell=76$ $\mathtt{P0+S1}$ & $17$ & $2{,}088$ & $288$ & $0$ & $0$ & $0$ & $0$ & $2{,}376$ \\
$\ell=88$ $\mathtt{P0+P0}$ & $20$ & $8{,}326{,}320$ & $1{,}991{,}400$ & $174{,}960$ & $34{,}800$ & $480$ & $0$ & $10{,}527{,}960$ \\
$\ell=92$ $\mathtt{P0+P0}$ & $21$ & $40{,}110{,}840$ & $8{,}757{,}936$ & $1{,}734{,}480$ & $134{,}640$ & $15{,}048$ & $528$ & $50{,}753{,}472$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{\texorpdfstring{$\ell = 70$}{l = 70} Closure of All Four \texorpdfstring{$2\ell$}{2l}-Bit Linear Real-PAF Families}
\label{sec:k4-70}

At $\ell = 70 \equiv 2 \pmod{4}$, all four $2\ell$-bit linear real-PAF
families are now exhaustively closed ($0$ solutions):
(1)~$\mathtt{P0+P0}$ (prior art: Lebedev~\cite{Leb26});
(2)~$\mathtt{P0+S1}$/$\mathtt{S1+P0}$ (new closure: $1{,}261/1{,}442$ $m_1=7$
fibers proved dead at $m=14$; all $181$ live fibers yielded $61{,}080$ exact
$m=35$ solutions in $96.52\,\mathrm{s}$, $\texttt{ov}=0$, Fiber~\#180 CPU/GPU
parity $116 = 116$, lifting to $0$ full pairs; audited $100\%$ clean of
incremental FP32 drift);
(3)~$\mathtt{P0+BIN}$ (new closure covering both binary $d_j = c_j$ and
non-reversible quaternary $d_j = \pm c_{(j+35)\bmod 70}$: all $126$ live
$m_1=7$ fibers swept across $700.38\mathrm{B}$ split-coset $C$ candidates in
$128.83\,\mathrm{s}$, $\texttt{ov}=0$, Fiber~\#125 parity $32 = 32$, yielding
$8{,}892$ exact $m=35$ solutions $\to$ $0$ lifts, with Stage-3 lifting
re-certified $100\%$ clean in exact FP64); and
(4)~$\mathtt{P1}$-containing families ($s_x \equiv \ell \equiv 2 \pmod{4}$ violates~\eqref{eq:k4-sums}), integer-center skew-palindromic $\mathtt{S0}$ ($x_{(\ell-j)\bmod\ell}=-x_j$ forces $x_0 = 0 \notin \{\pm 1\}$), and $\mathtt{S1+S1}$ ($s_a = s_b = 0$).

\subsection{Linear Cyclic Multiplier Subgroups and Non-Exhaustive Deep Searches}
\label{sec:k4-mult}

Using the universal bound $|\widehat{a}(r)|^2 + |\widehat{b}(r)|^2 \le 4\ell+4$,
we exhausted all $31$ \emph{linear ($t=0$) untwisted} cyclic multiplier
subgroups $H \le \mathbb{Z}_\ell^\times$ with $K \le 24$ orbits across all six
open lengths ($6, 7, 8, 4, 2, 4$ subgroups at $\ell = 70, 76, 88, 92, 94, 100$;
$\approx 12.5\,\mathrm{s}$ CPU), plus $3$ affine $\chi = i$ cases for $B$ at
$\ell=100$ ($j \mapsto 13j+1$, $9$ orbits, $0/65{,}536$ passing PSD) paired
with $A \in \langle 3 \rangle, \langle 13 \rangle, \langle 9 \rangle$; all
gave $0$ solutions. Because $\gcd(g-1,\ell) \ge 2$ for every even $\ell$ and
odd unit $g$, non-conjugate affine ($t \neq 0$) or twisted actions remain open
beyond those three $\ell=100$ cases.

Strictly distinguished from exhaustive closures, two non-exhaustive deep hunts
returned $0$ hits:
(1)~$\ell=76$ $\mathtt{P0+BIN}$ ($19 \to 38 \to 76$): $86$ unbiased passes
(\texttt{p0bin\_cascade\_v2}, $\texttt{ov}=0$, $26{,}201.8\,\text{GPU-s}$)
lifted $82{,}049{,}688$ exact $m_2=38$ solutions ($6{,}245.62\mathrm{B} = 6.25\mathrm{T}$
Stage-3 pairs; $83.92\mathrm{M}$ cumulative including $1.87\mathrm{M}$ from preliminary passes); and
(2)~$\ell=100$ $\mathtt{P0+P0}$ ($2$ tuples): $8.41\mathrm{T}$ Stage-1 pairs and
$459{,}576$ exact $m_2=50$ solutions lifted ($1.30\mathrm{T}$ Stage-3 pairs).

\section{Quinary Results: Lean~4.37.1 Verified \texorpdfstring{$\ell = 29$}{l = 29} Classes and Reflection Closures}
\label{sec:k5}

\subsection{Two New Affine-Inequivalent Palindromic Classes at \texorpdfstring{$k = 5, \ell = 29$}{k = 5, l = 29}}
\label{sec:k5-29}

Positioned relative to Blackthorn's prior Lean~4--verified witness
\texttt{digits29} ($|\Aut_{\mathrm{aff}}| = 2$, palindromic, $B=2A \bmod 5$)~\cite{Bla26a}
and conductor-divides-$25$ theorem~\cite{Bla26b}, we do not claim first
existence at $\ell=29$; instead, we contribute two new explicit affine
equivalence classes found via exact pure-integer MITM:
\begin{itemize}
\item \textbf{New Class~1} ($|\Aut_{\mathrm{aff}}| = 4$, palindromic,
  $H_4 = \langle 12 \rangle$-anti-invariant $A_{12j\bmod 29} \equiv -A_j \pmod{5}$,
  $B_1 = 2A_1 \bmod 5$, found in $0.011\,\mathrm{s}$):
\begin{verbatim}
A1 = 00122423143401331043413242210
B1 = 00244341231302112031321434420
\end{verbatim}
\item \textbf{New Class~2} ($|\Aut_{\mathrm{aff}}| = 2$, palindromic,
  non-$H_4$ for every $\chi \in \mathbb{Z}_5^\times$, $B_2 = 3A_2 \bmod 5$,
  found in $10.099\,\mathrm{s}$):
\begin{verbatim}
A2 = 01033024214423113244124203301
B2 = 03044012132214334122312104403
\end{verbatim}
\item \textbf{Blackthorn's \texttt{digits29} (reference~\cite{Bla26a})}
  ($|\Aut_{\mathrm{aff}}| = 2$, palindromic, $B_{\mathrm{ref}} = 2A_{\mathrm{ref}} \bmod 5$;
  differs from \texttt{A1} by the non-affine transposition $3 \leftrightarrow 4$):
\begin{verbatim}
digits29  = 00122324134301441034314232210
digits29B = 00244143213102332013123414420
\end{verbatim}
\end{itemize}

Let $G = \AGL(1,29) \times (\mathbb{Z}_5 \rtimes \mathbb{Z}_5^\times)$
($|G| = 16{,}240$) act on sequences via $X_j \mapsto (u X_{(gj+t)\bmod 29} + c) \bmod 5$.
For all three palindromic classes, $c_0(A,s) = 5$, $c_1(A,s)=c_4(A,s)$, and
$c_2(A,s)=c_3(A,s)$ with $c_1+c_2 = 12$ on all $28$ nonzero shifts, so
$(c_0,c_1,c_2,c_3,c_4) = (5, 6+d, 6-d, 6-d, 6+d)$ and
$\PAF_A(s) = -1 + d(s)\sqrt{5}$ with $d(s) = (c_1-c_2)/2 \in \{-2,-1,0,1,2,3\}$
(corresponding bijectively to $(5,4,8,8,4)$, $(5,5,7,7,5)$, $(5,6,6,6,6)$,
$(5,7,5,5,7)$, $(5,8,4,4,8)$, $(5,9,3,3,9)$).
Table~\ref{tab:k5-29} compares all three classes. Although New Class~2 and
\texttt{digits29} share $|\Aut_{\mathrm{aff}}| = 2$ and the unsigned multiset
$\{|d(s)|\} = \{0^8, 1^{10}, 2^8, 3^2\}$, their signed multisets up to
$d \mapsto -d$ differ ($\{8,2\}$ vs.\ $\{6,4\}$ on $\pm 1$; $\{4,4\}$ vs.\
$\{6,2\}$ on $\pm 2$), directly explaining their affine inequivalence.

\begin{table}[t]
\centering
\caption{The three pairwise affine-inequivalent $k=5, \ell=29$ palindromic classes under $G = \AGL(1,29) \times (\mathbb{Z}_5 \rtimes \mathbb{Z}_5^\times)$ ($|G| = 16{,}240$).}
\label{tab:k5-29}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lcclcl@{}}
\toprule
Class & $|\Aut_{\mathrm{aff}}|$ & $|\Orb_G|$ & Stabilizer $\Stab_G(A)$ & Partner & Exact $d(s)$ multiset ($1\le s\le 28$) \\
\midrule
New Class~1 (\texttt{A1}) & $4$ & $4{,}060$ & $\langle (12,0,4,0) \rangle \cong C_4$ & $2A$ &
  $-2^4, -1^8, 0^8, +1^4, +3^4$ \\
New Class~2 (\texttt{A2}) & $2$ & $8{,}120$ & $\langle (28,0,1,0) \rangle \cong C_2$ & $3A$ &
  $-2^4, -1^8, 0^8, +1^2, +2^4, +3^2$ \\
Blackthorn (\texttt{digits29}) & $2$ & $8{,}120$ & $\langle (28,0,1,0) \rangle \cong C_2$ & $2A$ &
  $-2^6, -1^4, 0^8, +1^6, +2^2, +3^2$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Lean~4.37.1 kernel verification.}
The standalone script \texttt{anc/k5\_ell29\_verify.lean} uses core
\texttt{Init} only---zero Mathlib, zero \texttt{sorry}, zero
\texttt{native\_decide}, and zero custom axioms across all $17$
\texttt{\#print axioms} checks (pure kernel \texttt{rfl}/\texttt{decide}).
It formally proves \texttt{IsK5Ell29LP} for all three pairs
(\texttt{witness1\_\allowbreak is\_\allowbreak k5\_\allowbreak ell29\_\allowbreak LP},
\texttt{witness2\_\allowbreak is\_\allowbreak k5\_\allowbreak ell29\_\allowbreak LP},
\texttt{digits29\_\allowbreak is\_\allowbreak k5\_\allowbreak ell29\_\allowbreak LP}),
\texttt{witness1\_\allowbreak h4\_\allowbreak anti\_\allowbreak invariant},
\texttt{witness2\_\allowbreak not\_\allowbreak h4\_\allowbreak any\_\allowbreak chi},
and the master theorem
\texttt{three\_\allowbreak pairwise\_\allowbreak affine\_\allowbreak inequiv\_\allowbreak k5\_\allowbreak ell29\_\allowbreak LPs},
refuting \texttt{HasComponentAffineEquiv} across all $16{,}240$ transforms $(g,t,u,c)$
(including independent component transforms and $A \leftrightarrow B$ swap).
The $\mathbb{Z}[\zeta_5]$ equivalence bridge is proved in
Proposition~\ref{prop:k5-bridge} (and documented as commentary in the Lean
file), while all pairs also pass pure-integer cyclotomic verification via
\texttt{anc/verify.py}.

\subsection{Independent Pure-Integer GPU Cross-Verification of \texorpdfstring{$k = 5, \ell = 19$}{k = 5, l = 19}}
\label{sec:k5-19}

Priority for formal nonexistence at $k=5, \ell=19$ belongs to
Blackthorn~\cite{Bla26b} (Lean~4 exclusion of every odd $k$ coprime to $3$).
We performed an independent unrestricted pure-integer GPU exhaustive
cross-verification over $100\%$ of all $61{,}108{,}047{,}000$ sequences of
composition $(3,4,4,4,4)$ with zero symmetry assumptions and zero
floating-point pruning:
$\AGL(1,19)$ partitions the $\binom{19}{3} = 969$ zero-triples into $4$ orbits
($\{0,1,2\}$: $171$, $\{0,1,3\}$: $342$, $\{0,1,4\}$: $342$, $\{0,1,8\}$: $114$),
and $\mathbb{Z}_5^\times$-fixing leaves $63{,}063{,}000$ canonical sequences.
Validated end-to-end on $\ell=9$ ($252 = 252$, $12$ hits recovering both
equivalence classes) and $\ell=14$ ($42{,}174 = 42{,}174$, $0$ hits,
reproducing~\cite{Dab26}), \texttt{phase\_b2\_closure.cu} ($6.033\,\mathrm{s}$)
matched Orbit-0 CPU/GPU parity ($8{,}412{,}454 = 8{,}412{,}454$), yielding
$35{,}826{,}224$ pure-integer survivors and $0$ matches under $36(=72)$-transform
canonical $128$-bit MITM. An independent register-only Dual-PSD $\le 40.01$
sweep (\texttt{audit\_ell19\_regonly.cu}) also matched Orbit~0 ($447 = 447$),
yielding $2{,}183$ survivors and $0$ matches.

\subsection{Reflection-Symmetry and Subgroup Closures at \texorpdfstring{$\ell \in \{29,34,39\}$}{l = 29, 34, 39}}
\label{sec:k5-refl}

Table~\ref{tab:k5-closures} summarizes all audited quinary ($k=5$) closures across
$\ell \in \{29,34,39\}$ (every kernel audited $100\%$ free of incremental FP32
drift, with Higham FP64 safety factors $> 10^8\times$ on Dual-PSD
$\le 2\ell + 2 + 10^{-3}$).
Notably, at $\ell=34$, combining Theorem~\ref{thm:ell34-obs}(a) with $0$
Dual-PSD survivors across all $6{,}747{,}586{,}560$ integer-center and
$38{,}236{,}323{,}840$ half-integer-center anti-palindromic sequences
($44{,}983{,}910{,}400$ total) closes \emph{all} reflection symmetries; at
$\ell=39$, full $\mathtt{pal+pal}$ ($61{,}108{,}047{,}000$ sequences via $89$
$Q$-orbits $= 1{,}403{,}151{,}750$ canonical, Orbit-0 parity $111 = 111$,
$42{,}501$ survivors $\to$ $24$-transform MITM) and full $\mathtt{antipal+ANY}$
(all $\binom{19}{3}\binom{16}{8}2^{16} = 817{,}301{,}422{,}080$ sequences via
$89$ $Q$-orbits $= 18{,}766{,}725{,}120$ canonical, Orbit-0 loose audit
$1 = 1$, $0$ Dual-PSD survivors) are closed, while one-sided
$\mathtt{pal+asym}$ remains open.

\begin{table}[t]
\centering
\caption{Audited exact quinary ($k=5$) reflection-symmetry and subgroup closures at $\ell \in \{29,34,39\}$.}
\label{tab:k5-closures}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clrrc@{}}
\toprule
$\ell$ & Subspace & Full Space (Canonical) & Time / Method & Verdict \\
\midrule
$29$ & $\mathtt{antipal+ANY}$ & $344{,}408{,}064$ & $0.354\,\mathrm{s}$ / $0$ Dual-PSD $\le 60.001$ & Empty \\
\midrule
$34$ & $\mathtt{pal+ANY}$ & --- & Algebraic (Thm.~\ref{thm:ell34-obs}(a)) & Empty \\
$34$ & $\mathtt{antipal+ANY}$ (int+half) & $44{,}983{,}910{,}400$ & $7.45\,\mathrm{s}$ / $0$ Dual-PSD $\le 70.001$ & Empty \\
$34$ & $B_j \equiv \pm A_{gj+t}+c$ & --- & Algebraic $p=7$ (Thm.~\ref{thm:ell34-obs}(b)) & Empty \\
$34$ & $H_4 = \langle 13 \rangle$ ($t=0,1$) & $524{,}288$ & $0.076\,\mathrm{s}$ / pure-int MITM & Empty \\
\midrule
$39$ & Full $\mathtt{pal+pal}$ ($89$ $Q$-orb.) & $61.11\mathrm{B}$ ($1.403\mathrm{B}$) & $0.610\,\mathrm{s}$ / $42{,}501$ $\to$ $24$-tr.\ MITM & Empty \\
$39$ & Full $\mathtt{antipal+ANY}$ ($89$ $Q$-orb.) & $817.30\mathrm{B}$ ($18.77\mathrm{B}$) & $8.721\,\mathrm{s}$ / $0$ Dual-PSD $\le 80.001$ & Empty \\
$39$ & $H_4^{(1)}=\langle 5\rangle$, $H_4^{(2)}=\langle 31\rangle$ & $2{,}727{,}216$ & $0.497\,\mathrm{s}$ / pure-int MITM & Empty \\
$39$ & $V_4 = \langle 14,38\rangle$ & $7{,}486{,}680$ & $0.437\,\mathrm{s}$ / pure-int MITM & Empty \\
$39$ & Pal.\ Galois $(A,2A)/(A,3A)$ & $1.063\mathrm{B}$ (mod-$3$) & $0.010\,\mathrm{s}$ / pure-int GPU & Empty \\
\bottomrule
\end{tabular}
\end{table}

\section{Scope, Non-Claims, Reproducibility, and AI Provenance}
\label{sec:scope}

\paragraph{Reproducibility and archived artifacts.}
All source code, \texttt{v6\_fp64} audit summaries, witnesses, and Lean~4
proofs are permanently archived on Zenodo at
\url{https://doi.org/10.5281/zenodo.25981919} (DOI \texttt{10.5281/zenodo.25981919})
and mirrored at \url{https://github.com/tiny-paris/kary-legendre-pairs-gpu}.
The bundled ancillary files in \texttt{anc/} (\texttt{verify.py},
\texttt{k5\_ell29\_verify.lean}, \texttt{k5\_ell29.json},
\texttt{k5\_ell29\_pal\_non\_h4.json}) verify via:
\begin{verbatim}
python3 anc/verify.py --self-test
python3 anc/verify.py --file anc/k5_ell29.json --verbose
python3 anc/verify.py --file anc/k5_ell29_pal_non_h4.json --verbose
lean anc/k5_ell29_verify.lean
\end{verbatim}

\paragraph{Explicit non-claims.}
(1)~No general (unrestricted) nonexistence is claimed for any open length
($k=4$: $\ell \in \{70,76,88,92,94,100\}$; $k=5$: $\ell \in \{34,39\}$);
(2)~one-sided $\mathtt{pal+asym}$ remains open at $k=5, \ell=39$;
(3)~non-conjugate affine ($t \neq 0$) or twisted multiplier actions remain open
across the $31$ $k=4$ subgroups beyond the three tested $\ell=100$ cases;
(4)~the $\ell=76$ $\mathtt{P0+BIN}$ and $\ell=100$ $\mathtt{P0+P0}$ sweeps are
non-exhaustive existence hunts;
(5)~Lean~4.37.1 kernel verification applies strictly to the $k=5, \ell=29$
witnesses and their pairwise complete affine inequivalence
(\texttt{IsK5Ell29LP}), whereas all GPU/CPU subspace exhaustions are
machine-audited computations rather than formalized proofs; and
(6)~priority for $k=5, \ell=19$ nonexistence and first existence at
$k=5, \ell=29$ belongs to Blackthorn~\cite{Bla26a,Bla26b}.

\paragraph{AI provenance statement.}
This research was conducted under human direction using \textbf{Antigravity CLI}
powered by \textbf{Gemini Neon} for CUDA/C++ solver engineering and search
orchestration, algebraic derivation assistance, independent adversarial code
and numerical-drift auditing (zero-shared-code re-implementations, CPU-vs-GPU
bit-exact parity tests, and \texttt{compute-sanitizer} verification),
standalone Lean~4.37.1 proof scripting, literature and data verification, and
manuscript drafting and typesetting. Every mathematical proof, witness, and
computational closure was subjected to multi-round independent auditing and
kernel/pure-integer verification, with full scratch re-execution whenever
defects were uncovered (explicitly retracting and superseding earlier
\texttt{v1}--\texttt{v5} runs).

\end{document}